\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,top=.88in,bottom=.9in,headheight=14pt,headsep=17pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,mathtools}
\usepackage{xcolor,fancyhdr,microtype}
\definecolor{ink}{RGB}{34,68,85}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={Mark Gladden},pdftitle={Ten annular heat traces determine genus-two SU(2) holonomy and a common gain}]{hyperref}
\usepackage{enumitem,tikz}
\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=3pt}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\SU}{\mathrm{SU}(2)}
\newcommand{\R}{\mathbb R}\newcommand{\F}{\mathbb F_2}\newcommand{\Z}{\mathbb Z}
\newcommand{\tr}{\operatorname{tr}}\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Real}{\operatorname{Re}}\newcommand{\Imag}{\operatorname{Im}}
\newcommand{\one}{\mathbf 1}\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\X}{\mathcal X}\newcommand{\pos}{\mathbb R_{>0}}
\newcommand{\diff}{\,\mathrm d}
\newcommand{\tagline}[1]{\medskip\noindent\textbf{#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries Ten annular heat traces determine genus-two\\[3pt]
$\boldsymbol{\mathrm{SU}(2)}$ holonomy and a common gain\par}
\smallskip
{\normalsize Mark Gladden\par}
{\small EQP AI, independent research laboratory\par}
\end{center}
\begin{abstract}
On a known marked surface, an annular Dirichlet heat trace is a scalar function of the holonomy around its core. We construct a bank of ten labeled annuli whose exact, calibrated readings at one fixed temperature determine a flat $\SU$ system up to simultaneous conjugation and a common unknown positive gain. The ten half traces form the off-diagonal entries of a five-point Gram matrix. The genus-two relation forces its restriction to the centered subspace to be singular; a quantitative condition on the calibrated response curves makes this singularity select exactly one gain. The count is sharp: any nine fixed functions of individual word traces fail even at known gain, by an incidence argument using quaternion-group representations. We realize a successful and an ambiguous ten-annulus design on the same smooth metric and in the same word classes. We also give an existence construction by thin compensated annuli on a preassigned smooth background, and distinguish exact identification from the exposure needed for statistical reconstruction.
\end{abstract}
\section{The experiment and its sharp count}
Let $S$ be a closed, connected, oriented, marked surface of genus two. The unknown is
\[
 \bigl(a,[\rho]\bigr)\in\pos\times\X,\qquad
 \X=\operatorname{Hom}(\pi_1(S),\SU)/\SU .
\]
The marking fixes the words, not a spatial frame in the fiber. We use the defining complex two-dimensional representation. Given a smooth metric, a known smooth real potential $q$, a fixed $\beta>0$ and an embedded annulus $\Omega$ with smooth boundary, take the positive reading
\begin{equation}\label{eq:obs}
 Y_\Omega=a\,\Tr\exp\{-\beta(\nabla_\rho^*\nabla_\rho+q)_{\Omega,D}\}
         =a H_\Omega(s),\quad s=\tfrac12\tr\rho(w_\Omega).
\end{equation}
Here $D$ means Dirichlet at both walls, and $w_\Omega$ denotes a core up to conjugacy and inversion. The two holonomy eigenspaces give scalar twists $e^{\pm i\theta}$, $\cos\theta=s$. Complex conjugation intertwines their operators, so the trace is twice the one-line trace. Calibration means that the \emph{whole function} $H_\Omega$ in the units before multiplication by $a$ is known. Different domains may intersect: each defines its own boundary-value experiment.

The identification theorem uses ten exact positive readings $Y_e=aH_e(s_e)$. The marked word labels and the complete calibrated curves $H_e$ are known in the absolute pre-gain units of \eqref{eq:obs}, for the specified metric, potential, temperature, and Dirichlet walls. The sole unknown multiplicative factor is the common $a>0$. A common unknown rescaling of all the calibration curves would be indistinguishable from a change in $a$. Section~\ref{sec:noise} states separately what follows under a specified counting model.

\begin{theorem}[Instrument count]\label{th:main}
On each such preassigned smooth background and at every prescribed $\beta>0$ there are ten fixed labeled annuli of positive width for which \eqref{eq:obs} is jointly injective in $a$ and $[\rho]$. Conversely, on any such surface, no choice of nine or fewer fixed individual words and scalar response functions of their half traces separates all marked representations, even with $a$ known. On one smooth surface with $q=0$ there are two ten-annulus instruments in exactly the same marked free classes, at the same temperature and the same positive width: one is jointly injective, while the other admits an exact gain ambiguity despite every one of its rows being strictly increasing.
\end{theorem}
The proof distinguishes three design decisions. Section~\ref{sec:gram} selects ten simple words; Section~\ref{sec:gain} specifies a condition on their response curves, rather than presuming injectivity after the gain is lost. For a particular bank the decoder in Theorem~\ref{th:gain} uses the uniform condition \eqref{eq:box}, including its endpoints. Sections~\ref{sec:exact} and~\ref{sec:thin} verify that condition by two different geometric constructions. The adverse bank in Section~\ref{sec:exact} shows that monotonicity and the ten word labels alone do not guarantee it. The converse in Section~\ref{sec:nine} permits \emph{arbitrary} fixed words, not just simple ones. It does not cover adaptive selection, domains reading several words at once, multiple independent signals from a single domain, or different observables.

\tagline{Relation to previous work}
Goldman and Xia~\cite[Thm.~2.1, Prop.~2.2]{GX} construct simple-curve trace generators for the character ring, using words up to length three in suitable generators. For four free generators their general list has $4+6+4$ terms. Charles and March\'e~\cite{CM} study the trace functions of multicurves as functions on the $\SU$ representation space. Kirk~\cite[Lem.~4.2]{Kirk} proves the common-normal property for the same reversed quaternion product that occurs in our marking. We use that property to produce a singular centered Gram, not as a new structural theorem about the character space. Ring generation, separation on the real compact character space and separation \emph{after} nonlinear response functions and loss of a common scale are different questions. Classical multidimensional scaling uses centering to recover Gram information from distance data~\cite{LM}; here the trial scale moves the decoded Gram entries, and centered singularity is an equation for that scale. Eskin and Ralston~\cite{ER} recover cosine-of-flux information from a magnetic annular wave trace, rather than from a bank of single-temperature heat readings. The theory of blind gain calibration includes bilinear models with ambiguity groups~\cite{LLB}; in \eqref{eq:obs} the common multiplier is identifiable, not an equivalence one quotients out.

\section{Ten difference words and a centered null vector}\label{sec:gram}
Present $S$ by a disk with four oriented untwisted bands and one capping disk. The positive band ends $A,B,C,D$ occur in that order, followed by the four negative ends in the same order. Walking around the boundary advances five places modulo eight (cross a band, then turn to the next end). There is one boundary component; capping gives Euler characteristic $1-4+1=-2$ and, with these orientations, the relation
\begin{equation}\label{eq:rel}
 A B^{-1} C D^{-1} A^{-1} B C^{-1} D=1 .
\end{equation}
Use the same letters for their holonomies. Put $(Q_0,Q_1,Q_2,Q_3,Q_4)=(1,A,B,C,D)$. The instrument uses all ten unordered edges $e=ij$ ($0\le i<j\le4$), with core $Q_iQ_j^{-1}$ standing for the corresponding word. Each singleton has a simple band core. For a pair of bands, traverse one forwards and the other backwards, joining their positive ends by one arc in the disk and their negative ends by another; the two arcs may be taken disjoint. This describes a simple representative with the stated signs. Simultaneous drawings with allowed intersections are detailed below.

Identify $\SU$ with the unit quaternions $(r,v)\in\R\oplus\R^3$, so $\frac12\tr Q=r$. The product has scalar part $rs-v\cdot w$ and vector part $rw+sv+v\times w$. Consequently
\begin{equation}\label{eq:gram}
 G_{ij}=\Real(Q_iQ_j^{-1})=Q_i\cdot Q_j,\qquad G_{ii}=1.
\end{equation}
No triple-word data or imaginary components are measured.

\begin{lemma}\label{lem:gram}
For any solution of \eqref{eq:rel}, the four imaginary vectors span a space of dimension at most two. The matrix $G$ is positive semidefinite and has a null vector of nonzero length in $V=\one^\perp\subset\R^5$. Conversely, equality of the ten entries \eqref{eq:gram} for two solutions implies common $\SU$ conjugacy.
\end{lemma}
\begin{proof}
Set $(U,V_1,W,X)=(A,B^{-1},C,D^{-1})$. The relation $UV_1WX=XWV_1U$ conjugates $UV_1W$ to $WV_1U$. Taking their equal real parts and expanding gives
\[
 0=\Real(UV_1W)-\Real(WV_1U)=-2\det(\Imag U,\Imag V_1,\Imag W).
\]
The identity $V_1WXU^{-1}=U^{-1}XWV_1$ has the same reversed form. Iterating omits each letter in turn. Inverting a unit quaternion changes only the sign of its imaginary part; hence all four three-vector determinants vanish. Thus $Q_0,\ldots,Q_4$ lie in a real space of dimension at most three. Their Gram has rank at most three and is positive semidefinite. Since $\dim V=4$, its kernel meets $V$ nontrivially.

For the converse, $r_i=G_{0i}$ and the full imaginary Gram is $G_{ij}-r_ir_j$ ($i,j>0$). Equal Grams induce an isometry of the two vector spans: a linear combination is zero exactly when its Gram norm is zero. Extend this isometry orthogonally in $\R^3$. If its determinant is negative, compose with the reflection perpendicular to a normal to the target span. That reflection fixes all target vectors. Every proper rotation is conjugation by a unit quaternion (use its half-angle about its axis), leaving all real parts unchanged. This includes the zero- and one-dimensional spans.
\end{proof}
The argument requires neither a generic chart nor a characterization of the set of feasible Grams. Positive semidefinite rank at most three is used only as a necessary condition.

\section{Solving for the common gain}\label{sec:gain}
Write $\ell_e=\log H_e$. Assume each row is positive and $C^1$ on $[-1,1]$ with $\ell'_e>0$, with derivatives at the endpoints understood one-sidedly. A sufficient \emph{joint} calibration condition is that some $b>0$ and $0\le d<5/19$ satisfy
\begin{equation}\label{eq:box}
       1-d\ \le\ b/\ell'_e(s)\ \le\ 1+d
 \quad(-1\le s\le1,\ e=ij).
\end{equation}
Arbitrary known positive multiplicative constants in individual $H_e$ leave this test unchanged. Extend $u_e=\ell_e^{-1}$ outside its physical interval by the tangent line at either endpoint. Then for all $z\in\R$ and $h>0$,
\begin{equation}\label{eq:sec}
 |u_e(z-h)-u_e(z)+h/b|\le dh/b .
\end{equation}
The extension is for evaluating trial gains, not a physical assumption about signals outside the interval.

\begin{theorem}[One-dimensional decoder]\label{th:gain}
Given $y_e=\log Y_e$, form $M_y(t)$ with diagonal $1$ and symmetric off-diagonals $u_e(y_e-t)$. Put
\[
 \psi_y(t)=\min_{\substack{x\in V\\\norm{x}_2=1}}x^\top M_y(t)x .
\]
Under \eqref{eq:box} there is exactly one zero $t(y)$. For physically generated data, $\exp t(y)=a$ and $M_y(t(y))=G$. Thus the ten unnormalized readings determine the marked representation and the gain.
\end{theorem}
\begin{proof}
For centered $x\ne0$, let $p,n$ count its positive and negative entries, and let $S_+$ be their common unsigned mass. Cauchy--Schwarz gives
\[
 \frac{\norm{x}_1^2}{\norm{x}_2^2}
 \le \frac{4S_+^2}{S_+^2(1/p+1/n)}
 \le \frac{24}{5},\qquad p+n\le5.
\]
The extremal split is $2+3$. Hence $\sum_{i\ne j}|x_ix_j|\le(19/5)\norm{x}_2^2$. As $t$ increases by $h$, each off-diagonal decreases by $(h/b)(1+\varepsilon_{ij})$ with $|\varepsilon_{ij}|\le d$. The uniform part contributes $(h/b)\norm{x}_2^2$ on $V$ since $\sum_{i\ne j}x_ix_j=-\norm{x}_2^2$. Writing $\kappa=19/5$, minimization of the resulting two-sided bounds gives
\begin{equation}\label{eq:psi}
 (1-\kappa d)h/b\le\psi_y(t+h)-\psi_y(t)\le(1+\kappa d)h/b .
\end{equation}
Thus $\psi_y$ is continuous, strictly increasing and unbounded in both directions. At $t=\log a$ the matrix is $G$; Lemma~\ref{lem:gram} makes its minimum on $V$ zero. Recover the entries and apply the converse there.
\end{proof}
It is essential to restrict the quadratic form to $V$: the matrix $P_VM_y P_V$ on \emph{all} of $\R^5$ has a permanent zero along $\one$. The bound $5/19$ is sharp for strict positivity for every independent symmetric box of this form. Indeed $x=(3,3,-2,-2,-2)$ attains the centered inequality, and the corner $\varepsilon_{ij}=d\,\operatorname{sgn}(x_ix_j)$ attains the lower form bound. This is not a necessary condition for injectivity of a particular instrument.

\tagline{Perturbations}
For arbitrary logs with $\norm{y-y'}_\infty\le\eta$, the maximal row sum of the absolute matrix perturbation at fixed $t$ is at most $4(1+d)\eta/b$. Thus, with $K=4(1+d)/(1-\kappa d)$,
\begin{equation}\label{eq:stability}
 |t(y)-t(y')|\le K\eta,\qquad
 \max_{i,j}|M_y(t(y))_{ij}-M_{y'}(t(y'))_{ij}|
       \le (1+d)(1+K)\eta/b .
\end{equation}
Adding $c$ to every measured log just adds $c$ to the zero, leaving the decoded entries fixed. Noisy decoded entries need not describe any representation. Minimize the sup-norm discrepancy over actual relator solutions, a compact set. The fitted Gram differs from the true one by at most twice the original error, plus any optimization slack.

For a fixed calibrated bank let $m=(1-\kappa d)/b>0$. A trial value $\widehat t$ with exact residual $|\psi_y(\widehat t)|\le r$ has $|\widehat t-t(y)|\le r/m$ by \eqref{eq:psi}. If the input logs have error at most $\eta$, each extended inverse evaluation has error at most $\varepsilon_u$, and the numerical centered Rayleigh minimum has error at most $\varepsilon_\psi$ for the evaluated matrix, then a numerical residual at most $r$ gives the bound
\[
 \frac{r+\varepsilon_\psi+\kappa\bigl(\varepsilon_u+(1+d)\eta/b\bigr)}{m}.
\]
Indeed the entrywise inverse error contributes at most its bound times $\sum_{i\ne j}|x_ix_j|\le\kappa$ on the centered unit sphere. The estimate requires a numerical evaluator with these certified error bounds. The log-gain sensitivity in \eqref{eq:stability} grows as $d$ approaches $5/19$, and the decoded Gram error also contains $1/b$. Section~\ref{sec:noise} translates feasible Gram error into generator-orbit error.

\section{Why nine fixed single-word readings fail}\label{sec:nine}
For this argument use conventional handle generators $(a_1,b_1,a_2,b_2)$, with relation $\prod_{j=1}^2[a_j,b_j]=1$. This is another presentation of the same marked surface group. Write $E=H_1(S;\F)$ and use its nondegenerate alternating intersection form. The support of a word $w$ means its class $\bar w\in E$, not its set of letters.

\begin{theorem}[Fixed-word obstruction]\label{th:nine}
For any $m\le9$ fixed words $w_1,\ldots,w_m$, two marked representations into $\SU$ are not conjugate but have identical half traces on all $w_j$. In particular they give the same outputs for any separately prescribed functions of those half traces and the same gain.
\end{theorem}
\begin{proof}
A Lagrangian in $E$ is an isotropic plane $P=P^\perp$. For each such $P$, choose independent linear forms $\alpha,\delta$ spanning its annihilator in $E^*$. Define a representation into $Q_8=\{\pm1,\pm i,\pm j,\pm k\}$ by sending each handle generator $v$ to $i^{\alpha(\bar v)}j^{\delta(\bar v)}$, with exponents in $\{0,1\}$. Indeed the product of the two commutators is the sign with exponent
\[
 \sum_{j=1}^2\bigl(\alpha(\bar a_j)\delta(\bar b_j)+
                    \alpha(\bar b_j)\delta(\bar a_j)\bigr)=0 .
\]
Under symplectic duality the two forms correspond to vectors of $P$, so this is their zero intersection. Modulo the center, the value of any $w$ has coordinates $(\alpha(\bar w),\delta(\bar w))$. Thus its half trace is $\pm1$ on supports in $P$ and zero otherwise.

If the measured supports in $P$ fail to span $P$, choose a linear form $\tau$ vanishing on those supports but nonzero at some $z\in P$. Twist the representation by the character $w\mapsto(-1)^{\tau(\bar w)}$. The measured traces agree: the central values measured have not changed, and a sign never changes a zero trace. A word with support $z$ exists and has its nonzero trace negated. Hence the two representations cannot be conjugate.

There are 15 nonzero supports. Each is in exactly three Lagrangians, since those through $v\ne0$ correspond to lines in the two-dimensional symplectic quotient $v^\perp/\langle v\rangle$. Each plane contains three nonzero supports, so there are 15 planes. To span every plane the measured supports must contribute at least $2\cdot15=30$ incidences. A nonzero support contributes three and the zero support none; nine words yield at most 27, allowing repetitions. The desired plane and twist follow.
\end{proof}
The bad alternative can depend on the chosen words. The obstruction does not come from counting the dimension of the character variety. In particular the number ten here concerns a restricted class of measurements, not the minimal dimension of an arbitrary coordinate embedding.

\section{Two exact instruments on the same metric}\label{sec:exact}
We first design the metric together with the annuli, taking $q=0$. This gives a finite-width realization with no thin-domain limit. On a flat product $(\R/L\Z)\times(-r,r)$ the scalar eigenvalues are
\[
 \bigl((2\pi k+\theta)/L\bigr)^2+\bigl(n\pi/(2r)\bigr)^2,\qquad
 k\in\Z,\ n\ge1 .
\]
Poisson summation on the circle and the two holonomy eigenlines give
\begin{equation}\label{eq:cylinder}
 H_{L,r}(s)=2\,\frac{L}{\sqrt{4\pi\beta}}\!
 \sum_{n\ge1}e^{-\beta(n\pi/2r)^2}\,f_z(s),\quad
 f_z(s)=1+2\sum_{k\ge1}z^{k^2}T_k(s),\quad z=e^{-L^2/(4\beta)} .
\end{equation}
Here $T_k(\cos\theta)=\cos k\theta$. The series and its $s$ derivative converge uniformly, including $s=\pm1$, since $\norm{T_k}_\infty\le1$ and $\norm{T_k'}_\infty\le k^2$. In particular
\begin{equation}\label{eq:tail}
 |f_z-1|\le B(z):=\frac{2z}{1-z},\qquad
 |f'_z/(2z)-1|\le D(z):=\frac{z(1+z)}{(1-z)^3}-z .
\end{equation}
In the derivative tail use $k^2-1\ge k$ for $k\ge2$. For $z\le1/64$ these inequalities give $0.96<(2z)f_z/f'_z<1.04$, so ten rows with a common $z$ satisfy \eqref{eq:box} with $b=2z$, $d=0.1$. A short heat response can therefore be \emph{mathematically} informative even when it is very weak in absolute units.

\subsection{Realizing intersecting product strips}
A single metric must realize all prescribed domains, not ten unrelated cylinder metrics. Here are explicit combinatorial data. Number the four singles $0,\ldots,3$ and the pairs $01,02,03,12,13,23$ by $4,\ldots,9$ respectively (indices in this paragraph refer to the four bands). Draw four private parallel lanes in each band. In cyclic order along the positive end of each band place:
\[
\begin{array}{c|cccc}
\text{band}&0&1&2&3\\ \hline
\text{lane order}&4,5,0,6&1,4,8,7&7,9,2,5&6,8,3,9 .
\end{array}
\]
Use the reversed order at its negative end. Draw all the ends on a convex disk. For a singleton join its two ends by one chord. For a pair join its positive ends together and its negative ends together. The latter chords cannot cross one another. Thus each circuit is simple and realizes its assigned word. Perturb endpoints preserving cyclic order to avoid triple intersections. The two chords with endpoint positions $a<b$ and $c<d$ cross exactly when one and only one of $c,d$ lies in $(a,b)$. Applying that test to the 16 chords gives, in row order, the crossing counts
\begin{equation}\label{eq:degrees}
 (n_e)_e=(6,10,10,6,6,10,10,6,10,6) .
\end{equation}
Their sum is 80, counting 40 vertices twice. Smooth the chord-to-lane joins away from crossings (Figure~\ref{fig:ribbon}).
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\begin{scope}[shift={(-3.4,0)}]
\draw[black!65] (0,0) circle (1.58);
\node at (-1.0681,1.5835) {$A^{+}$};
\node at (0.3644,1.8749) {$B^{+}$};
\node at (1.5835,1.0681) {$C^{+}$};
\node at (1.8749,-0.3644) {$D^{+}$};
\node at (1.0681,-1.5835) {$A^{-}$};
\node at (-0.3644,-1.8749) {$B^{-}$};
\node at (-1.5835,-1.0681) {$C^{-}$};
\node at (-1.8749,0.3644) {$D^{-}$};
\draw[black!46,thin] (-0.8396,1.3385)--(0.9597,-1.2552);
\draw[black!46,thin] (-0.0583,1.5789)--(-0.5951,-1.4636);
\draw[black!46,thin] (1.3387,0.8391)--(-1.2517,-0.9641);
\draw[black!46,thin] (1.5105,-0.4636)--(-1.5722,0.1572);
\draw[black!46,thin] (-0.9517,1.2613)--(1.4911,0.5224);
\draw[black!46,thin] (0.8381,-1.3394)--(-1.0913,-1.1426);
\draw[black!46,thin] (-0.5262,1.4898)--(1.5787,0.0647);
\draw[black!46,thin] (1.1468,-1.0868)--(-1.4646,0.5927);
\draw[black!46,thin] (0.6015,1.4610)--(1.0822,1.1512);
\draw[black!46,thin] (0.0709,-1.5784)--(-1.4932,-0.5164);
\draw[black!46,thin] (0.4644,1.5102)--(1.5732,-0.1461);
\draw[black!46,thin] (-0.1515,-1.5727)--(-1.5116,0.4599);
\draw[black!46,thin] (1.2583,0.9555)--(1.4624,-0.5980);
\draw[black!46,thin] (-1.3404,-0.8365)--(-1.5781,-0.0770);
\draw[ink,very thick] (-1.1555,1.0776)--(0.1410,1.5737);
\draw[ink,very thick] (0.5191,-1.4923)--(-0.4620,-1.5109);
\fill[black!65] (-1.1555,1.0776) circle (.022);
\fill[black!65] (0.1410,1.5737) circle (.022);
\fill[black!65] (0.5191,-1.4923) circle (.022);
\fill[black!65] (-0.4620,-1.5109) circle (.022);
\fill[black!65] (-0.9517,1.2613) circle (.022);
\fill[black!65] (1.4911,0.5224) circle (.022);
\fill[black!65] (0.8381,-1.3394) circle (.022);
\fill[black!65] (-1.0913,-1.1426) circle (.022);
\fill[black!65] (-0.8396,1.3385) circle (.022);
\fill[black!65] (0.9597,-1.2552) circle (.022);
\fill[black!65] (-0.5262,1.4898) circle (.022);
\fill[black!65] (1.5787,0.0647) circle (.022);
\fill[black!65] (1.1468,-1.0868) circle (.022);
\fill[black!65] (-1.4646,0.5927) circle (.022);
\fill[black!65] (-0.0583,1.5789) circle (.022);
\fill[black!65] (-0.5951,-1.4636) circle (.022);
\fill[black!65] (0.4644,1.5102) circle (.022);
\fill[black!65] (1.5732,-0.1461) circle (.022);
\fill[black!65] (-0.1515,-1.5727) circle (.022);
\fill[black!65] (-1.5116,0.4599) circle (.022);
\fill[black!65] (0.6015,1.4610) circle (.022);
\fill[black!65] (1.0822,1.1512) circle (.022);
\fill[black!65] (0.0709,-1.5784) circle (.022);
\fill[black!65] (-1.4932,-0.5164) circle (.022);
\fill[black!65] (1.2583,0.9555) circle (.022);
\fill[black!65] (1.4624,-0.5980) circle (.022);
\fill[black!65] (-1.3404,-0.8365) circle (.022);
\fill[black!65] (-1.5781,-0.0770) circle (.022);
\fill[black!65] (1.3387,0.8391) circle (.022);
\fill[black!65] (-1.2517,-0.9641) circle (.022);
\fill[black!65] (1.5105,-0.4636) circle (.022);
\fill[black!65] (-1.5722,0.1572) circle (.022);
\end{scope}
\begin{scope}[shift={(2.8,0)},scale=.94]
\fill[ink!5] (-2.25,-.68) rectangle (2.25,.68);
\fill[ink!5] (-.68,-1.75) rectangle (.68,1.75);
\draw[black!60] (-2.25,-.68)--(-.68,-.68)--(-.68,-1.75)
                 (.68,-1.75)--(.68,-.68)--(2.25,-.68)
                 (2.25,.68)--(.68,.68)--(.68,1.75)
                 (-.68,1.75)--(-.68,.68)--(-2.25,.68);
\draw[black!45,dashed] (-.68,-.68) rectangle (.68,.68);
\fill[ink!17] (-2.25,-.27) rectangle (2.25,.27);
\draw[ink,thick] (-2.25,0)--(2.25,0);
\draw[black!75,densely dotted,thick] (0,-1.75)--(0,1.75);
\draw[<->,thin] (-1.47,-.27)--(-1.47,.27);
\node[anchor=north] at (-1.47,-.74) {$2r$};
\draw[<->,thin] (-.68,1.98)--(.68,1.98);
\node[anchor=south] at (0,1.98) {$2R$};
\end{scope}
\end{tikzpicture}
\caption{Left: the disk chords, with the two arcs for $AB^{-1}$ highlighted. Opposite ports are joined by the band lanes (not drawn). Right: at one crossing, each core passes straight through a shared square of side $2R$. A narrower horizontal strip of full width $2r$ is shaded.}
\label{fig:ribbon}\end{figure}

Replace every crossing by a Euclidean square of side $2R$, with the two strands running straight across. Join successive squares along each drawn segment by an oriented rectangle of width $2R$. Every segment is used by exactly one row. For a prescribed $L_e>2R n_e$, set each of its bridge lengths to $(L_e-2Rn_e)/n_e$. The cyclic orders give the same embedded ribbon neighborhood as the drawing. The corners at which the resulting metric need not be smooth belong to its outer boundary. Each row visits its squares and bridges only once and returns with the same normal orientation, so its narrower strip $|r'|\le r<R$ is an embedded product of circumference $L_e$. Different rows may share a crossing square. Transport a neighborhood of all the closed narrower strips into the surface by the oriented ribbon identification; outside a slightly larger interior neighborhood interpolate with an arbitrary smooth metric using a cutoff. Convex combinations of positive definite forms are positive definite. This leaves the product geometries unchanged and makes no assertion that the whole surface is flat.

For example take $R=41/40$, $r=1$, $L_e=21$ and $\beta=21/\pi$: \eqref{eq:degrees} gives $2R\max n_e=20.5<21$. With $z=e^{-21\pi/4}$ the common response is $\sqrt{21}\,(\sum_{n\ge1}z^{n^2})f_z(s)$. Substitution in \eqref{eq:tail} gives the following uniform strict enclosures:
\begin{equation}\label{eq:numbers}
 \begin{aligned}
  3.148\cdot10^{-7}&<H<3.150\cdot10^{-7},\\
  4.326\cdot10^{-14}&<H'<4.328\cdot10^{-14}.
 \end{aligned}
\end{equation}
For reproducibility the supplement encloses $\pi$ via Machin's identity and alternating arctangent sums, bounds the exponential by alternating Taylor sums after range reduction, and uses $z<\sum_{n\ge1}z^{n^2}<z/(1-z)$. These are bounds on the actual Dirichlet response, not counts taken at a finite set of sample phases.

\subsection{A good and an adverse design with identical word labels}
Double the drawing: two nearby parallel copies of each row are disjoint from one another, while at an old crossing each copy crosses both copies of the other strand. Each copy now has $2n_e$ crossings. Use $R=41/80$, $r=1/2$, so $2R\max(2n_e)=20.5$. Any twenty lengths in $[21,30]$ can be prescribed independently on one surface. Hold $\beta=21/\pi$. Assign length 21 to the first ten curves. Their common $z$ certifies joint injectivity. Their full width is now one, so the absolute numbers in \eqref{eq:numbers} do \emph{not} apply to them.

For the second bank compare the identity representation with the commuting tuple $(u,u^2,u^3,u^4)$, where $u=(3+4i)/5$. The latter obeys \eqref{eq:rel} and is not conjugate to the identity. All ten of its edge labels $s_e$ are of the form $\Real u^k$, $1\le k\le4$. The recurrence $c_0=1$, $c_1=3/5$, $c_{k+1}=2c_1c_k-c_{k-1}$ gives $\max s_e=3/5$. A common gain ratio is possible if we can choose lengths satisfying
\[
 R_e(L):=\frac{H_{L,r}(1)}{H_{L,r}(s_e)}
          =\frac{f_{z(L)}(1)}{f_{z(L)}(s_e)}=1+10^{-8}
 \qquad\text{for all }e.
\]
The transverse factor and scalar prefactor both cancel. For $21\le L\le30$ the row is strictly increasing by \eqref{eq:tail}. The ratio is continuous and
\[
 \frac{2z(1-s_e)(1-D(z))}{1+B(z)}
 \ \le\ R_e(L)-1\ \le\
 \frac{2z(1-s_e)(1+D(z))}{1-B(z)} .
\]
At $L=21$ the lower bound exceeds $5\cdot10^{-8}$; at $L=30$ the upper bound is below $10^{-13}$. The intermediate value theorem gives a length in the open interval for every row. Install those lengths on the second copies \emph{before} collecting observations. Then gain 1 on the trivial representation and gain $1+10^{-8}$ on the commuting one give the same ten raw readings on this fixed instrument. With known gain each of the two instruments still separates representations by Lemma~\ref{lem:gram}. This distinguishes row invertibility from joint self-calibration. A particular preexisting system of ten collars is not certified by knowing only its words.

\section{Design on a prescribed background}\label{sec:thin}
Now fix the entire metric, potential and temperature, and vary \emph{only} the annular walls and cores. Thin Dirichlet tubes can retain a nonconstant potential determined by the core and ambient curvatures (compare Wittich~\cite{Wittich}). We compensate that potential and also need convergence of the phase \emph{derivative} up to the central holonomies. Neither fact follows just by evaluating a heat trace at a few real twists.

Choose simple smooth cores in the ten classes of Section~\ref{sec:gram}. In an embedded coordinate box meeting a core in one subarc, replace that arc by a small-amplitude cutoff sine graph, keeping it fixed near its ends. Its length can be made arbitrarily large by finite frequency while it remains embedded. At fixed frequency its length is continuous from the original value as the amplitude increases. Thus we can assign all cores the \emph{same drawn length} $L$, chosen long enough that $z=\exp(-L^2/(4\beta))\le1/64$. This is not a claim about shortest geodesics or a uniform radius of embeddedness.

\begin{lemma}[Compensated tube transfer]\label{lem:tube}
Let a smooth simple core have length $L$, arclength $s_0$, geodesic curvature $k_g$ and ambient Gauss curvature $K_0$ along it. Set $\lambda=(\pi/2)^2$ and
\[
 W_0=q|_{\rm core}-k_g^2/4-K_0/2,\qquad
 f=W_0/(2\lambda),\qquad w_h(s_0)=h(1+h^2f(s_0)).
\]
For small positive $h$ take the normal interval $(-w_h,w_h)$ at each point. If $H_h$ is its actual two-line Dirichlet response, then on the closed half-trace interval
\[
 e^{\beta\lambda/h^2} H_h(\cdot)\ \longrightarrow\
   \frac{2L}{\sqrt{4\pi\beta}}f_z(\cdot)
 \qquad\text{in } C^1([-1,1]).
\]
\end{lemma}
\begin{proof}
All constants below may depend on this fixed core, $q,L,\beta$. The normal exponential map gives smooth coordinates on a uniform small neighborhood of the compact embedded curve. Its metric is $\diff r^2+c(s_0,r)^2\diff s_0^2$, with $c=1,\ c_r=-k_g,\ c_{rr}=-K_0$ at $r=0$. In a periodic gauge, a real twist $\theta$ replaces $\partial_{s_0}$ by $D_\theta=\partial_{s_0}+i\theta/L$. Multiply the section by $c^{1/2}$ to remove the density, then set $r=w_h t$ and multiply by $w_h^{1/2}$, so $-1<t<1$ and the form domain is periodic $H^1$ with zero transverse boundary values. The transverse energy after the first change contributes the potential $c_{rr}/(2c)-c_r^2/(4c^2)$, by integration by parts. Together with $q$ this is $W_0+O(h)$ uniformly. In the tangential squared norm the positive coefficient is $c^{-2}=1+O(h)$ and $D_\theta$ is replaced by
\[
 D_\theta-\frac{w_h'}{w_h}(t\partial_t+1/2)-\frac{c_{s_0}}{2c},
\]
where $c_{s_0}$ is differentiated at fixed $r$ before substitution. The last two coefficients are respectively $O(h^2)$ and $O(h)$.

For clarity, let $B_h(\theta)$ denote the transformed scalar operator shifted by $-\lambda/h^2$ and compare to the nonnegative form
\[
 T_h(\theta)[v]=\norm{D_\theta v}^2+
    h^{-2}\bigl(\norm{\partial_t v}^2-\lambda\norm{v}^2\bigr).
\]
The pointwise transverse Poincar\'e inequality makes the term in parentheses nonnegative also fiber by fiber. Before integration in $s_0$, write $w_h^{-2}\norm{\partial_t v}^2_t$ as $w_h^{-2}(\norm{\partial_t v}^2_t-\lambda\norm{v}^2_t)+w_h^{-2}\lambda\norm{v}^2_t$. For the first part the relative error against $h^{-2}$ is $O(h^2)$; in the second part $\lambda(w_h^{-2}-h^{-2})=-2\lambda f+O(h^2)$, canceling $W_0$. The squared norm of the tangential error operator is at most $C(h^4\norm{\partial_t v}^2+h^2\norm v^2)$. Using $2|uv|\le h u^2+h^{-1}v^2$ for its cross term gives the real form bounds
\begin{equation}\label{eq:form}
 |B_h(\theta)[v]-T_h(\theta)[v]|
     \le Ch\bigl(T_h(\theta)[v]+\norm v^2\bigr).
\end{equation}
These constants do not depend on the real phase.

Min--max now brackets every eigenvalue by the corresponding ordered eigenvalue of $(1\pm Ch)T_h(\theta)\pm Ch$. The separated eigenvalues of $T_h$ are
\[
 ((2\pi k+\theta)/L)^2+h^{-2}\lambda(n^2-1),\qquad k\in\Z,\ n\ge1.
\]
The excited ($n>1$) heat sum tends to zero, dominated by the summable product at any fixed sufficiently small upper bound on $h$ and at half the fixed $\beta$. The two real eigenvalue bounds therefore squeeze the real-phase shifted trace to the ground-mode circle trace. These same comparisons give a uniform constant bounding the shifted trace at real phase, by periodicity in $\theta$.

To control endpoints after passing to $\cos\theta$, we give the Fourier tail argument. Complexify the periodic-gauge quadratic operator polynomially in the phase $\zeta$. In a finite Galerkin compression to a nested smooth form core, the Hermitian part at $\zeta=\theta+im$ is its real-phase compression minus multiplication (compressed) by $m^2|\diff s_0/L|^2$. The one-form norm is uniformly bounded on the tubes. For a finite matrix $D$, Schur triangularization and Jensen's inequality on the diagonal entries of its Hermitian part give
\[
 |\Tr e^{-\beta D}|\le \Tr e^{-\beta(D+D^*)/2}.
\]
Indeed each real part of a Schur diagonal eigenvalue is a diagonal entry of the Hermitian part in that basis, and the exponential is convex. Min--max in the compression and \eqref{eq:form} thus bound the modulus of every compressed shifted trace by $C\exp(Cm^2)$, independently of the dimension, the real phase, and small $h$. At fixed $h$, the Galerkin eigenvalues decrease to the actual ones on the real axis since the spaces exhaust the form core; the heat sums converge there by the same majorant. The locally bounded entire traces consequently converge on compact subsets to the unique analytic extension (normal families and the identity theorem). Periodicity on the real axis extends to the complex plane. Shifting the Fourier contour and optimizing $|m|$ gives coefficient bounds $C'e^{-c'k^2}$ uniform in $h$. This argument does not require treating a non-self-adjoint spectrum as a positive heat measure.

Real-phase convergence gives convergence of each Fourier coefficient by dominated convergence. Evenness in real $\theta$ pairs the $\pm k$ terms into $T_k(\cos\theta)$. Since $\sum k^2e^{-c'k^2}<\infty$, the Chebyshev derivative bound proves uniform convergence of the half-trace derivatives as well. Doubling the scalar trace and using Poisson summation identifies the limit asserted.
\end{proof}
For fixed $L$ the limit and its derivative have positive minima. Thus the ratio $bH_h/H_h'$ with $b=2z$ converges uniformly to $b f_z/f_z'$. The strict margin in \eqref{eq:tail} transfers \eqref{eq:box} with $d=0.1$ to all ten \emph{actual} sufficiently thin annuli at once. The exponentially small transverse multiplier cancels in this ratio, not in the absolute signal. This proves the preassigned-background assertion of Theorem~\ref{th:main}. The argument establishes existence of positive widths for each fixed background. It supplies neither a certified width-selection procedure from approximate metric data nor a uniform signal lower bound. It gives no certification of an unmodified prescribed bank.

\section{Orbit accuracy and the cost of a weak signal}\label{sec:noise}
For unitary marked tuples use the loss
\[
 d_{\rm orb}([\rho],[\sigma])=
 \min_{U\in\SU}\ \max_{1\le j\le4}
 \norm{\rho(A_j)-U\sigma(A_j)U^{-1}}_{\rm op},
 \qquad (A_1,\dots,A_4)=(A,B,C,D).
\]
It is important not to infer a Lipschitz inverse for the generators from the Lipschitz gain and Gram bounds. If two feasible Grams differ entrywise by at most $\Delta$, their real parts differ by at most $\Delta$ and the $4\times4$ imaginary Grams $P=X^\top X,Q=Z^\top Z$ by at most $3\Delta$ per entry. Here $X,Z$ are the $3\times4$ imaginary frames. Their best orthogonal Frobenius fit satisfies
\[
 \min_{O\in O(3)}\norm{X-OZ}_F^2
 =\tr(P+Q)-2\norm{XZ^\top}_*
 \le \norm{\sqrt P-\sqrt Q}_F^2 .
\]
The equality follows by singular-value decomposition; the nuclear norm equals that of $\sqrt P\sqrt Q$ by polar decomposition on the supports, and dominates its trace. Since $\norm{P-Q}_{\rm op}\le12\Delta$, operator monotonicity of the square root and $\sqrt{Q+cI}\preceq\sqrt Q+\sqrt c\,I$ bound $\norm{\sqrt P-\sqrt Q}_F\le2\sqrt{12\Delta}$. Repair the determinant on an unused normal of the frame being rotated so the fit is unchanged. For quaternionic matrices, the operator norm of a difference equals the Euclidean quaternion norm. It follows that $d_{\rm orb}\le C\sqrt\Delta$ (as $\Delta\le2$). This exponent cannot be improved globally: from the identity set $A=\exp(it)$ in one quaternionic circle and keep $B,C,D=1$. The orbit displacement is $2\sin(t/2)$ for small $t>0$, while all edge changes are at most $1-\cos t$.

\tagline{An optional counting model}
Exact heat traces are not samples. Suppose instead that independent row counts are Poisson with means $T_e aH_e(s_e)$, for fixed nonadaptive $T_e\ge0$ with $\sum_e T_e=T$. On a fixed successful instrument, bound the gain in a known positive compact interval. Equal exposure and clipping each count rate to a fixed compact positive interval containing all true rates give mean-square log error $O(T^{-1})$ for each row: interval projection is nonexpansive, log is Lipschitz there and the unprojected rate has variance $O(T^{-1})$. The maximum over ten keeps this order. Apply \eqref{eq:stability}, the feasible fit and Jensen's inequality. Expected orbit loss is $O(T^{-1/4})$, and expected absolute log-gain error is $O(T^{-1/2})$. Conversely, on the preceding one-generator path with the gain \emph{unchanged}, each row mean per exposure changes by $O(t^2)$. The Poisson relative entropy bound $D(\mathrm{Pois}(\mu)\Vert\mathrm{Pois}(\nu))\le(\mu-\nu)^2/\nu$ gives total entropy at most $C T t^4$ for any allocation. Take $t=cT^{-1/4}$ with small $c$; Pinsker's inequality and two-point testing bound worst expected orbit loss below by a positive multiple of $T^{-1/4}$ for $T\ge1$.

The hidden constant matters. For the full-width-two instrument in \eqref{eq:numbers}, choose gain 1 and $t=0.1$. For $T\le10^{24}$ the entropy is at most $T(4.328\cdot10^{-14})^2(1-\cos t)^2/(3.148\cdot10^{-7})<0.15$, so total variation is below $0.274$. Integrating the triangle inequality under the overlap of the two laws gives worst expected generator loss at least $2\sin(t/2)(1-0.274)/2>0.0362$. These are normalized exposure units, not a claim about a detector or a measurement time. Independent unconstrained gains, unknown row offsets, and nonflat fields are outside the identification theorem.

\clearpage\section*{Scope of the formal supplement}
The separate v1 Lean companion checks finite quaternion results. For ten labeled positive raw readings, it proves equality of the common gain and one simultaneous unit-quaternion conjugator under exact inverse calibration on feasible states and the global inverse-log secant hypothesis \eqref{eq:sec}. Positivity, the inverse relation, and the secant estimate are hypotheses of the formal theorem. The companion also checks the centered inequality and sharp witness, the octagon-to-Gram reduction, the signed-word obstruction for at most nine fixed words, and the simultaneous adverse-length selection given continuity and strict endpoint signs. The surface-group markings, geometric constructions, heat-operator and calibration analysis, analytical orbit-error bound, and Poisson claims are manuscript proofs outside this companion. Certified numerical evaluation and orbit fitting are outside the supplied implementation. The product-cylinder rational arithmetic check is separate Python evidence. This manuscript deposit contains the paper source. The companion and later decoder extension remain separate archived artifacts.

\section*{Research contributions and AI involvement}
Mark Gladden directed the research at EQP AI, selected the problems, developed research and validation methods, and oversaw the work. OpenAI models and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The paper presents written proofs and identifies the scoped Lean checks described above. Some parts of this contribution, but not all, have been checked and understood by a human.

\end{document}